\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={The (10,8)-problem of Brown, Erd\H{o}s and S\'os},
  pdfauthor={Peiwei Wu and Qian Peng}}
\setlist[enumerate]{leftmargin=2.25em,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\G}{\mathcal{G}_8^{(3)}}
\newcommand{\C}{\mathcal{C}}
\newcommand{\R}{\mathcal{R}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Infam}{\mathcal{I}}
\newcommand{\cl}[1]{C_{#1}^{<8}}
\newcommand{\pairs}[1]{\binom{#1}{2}}
\newcommand{\wt}[1]{\sum_{p\in\binom{V(#1)}{2}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dlink}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\wnote}[3]{\href{https://api.github.com/repositories/1483127203/contents/#2?ref=#1}{\emph{#3}}}
\newcommand{\sh}{\partial}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\title{The \texorpdfstring{$(10,8)$}{(10,8)}-problem of Brown, Erd\H{o}s and S\'os}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 17, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
The maximum number of triples on \(n\) vertices with no eight spanning
at most ten vertices is \((3/16+o(1))n^2\), as conjectured by Pikhurko
and Sun. We determine the minimum number of pairs needed by a finite
template in the packing theorem that gives this density. Suppose also
that any \(j\le7\) triples span at least \(j+2\) vertices. For
\(3m+r\) triples, where \(0\le r<3\) and \(m\) is sufficiently large,
the minimum number of pairs in supports of tight sets of at most four
triples is \(8m+3r+\lceil2\sqrt m\rceil\). Here a set is tight if it
spans two more vertices than it has triples. The same formula holds
with five in place of four. For six the excess over \(8m\) is
\(\Omega(m^{5/6})\). We also answer the
edge-deletion question of Glock et al.\ for eight triples. The worst
deletion cost is \(o(n^2)\) and exceeds \(n^{2-\varepsilon}\) for
every fixed \(\varepsilon>0\) and all sufficiently large \(n\).
\end{abstract}

\section{Introduction}\label{sec:intro}

How many triples can one choose on \(n\ge10\) vertices if every ten vertices
span at most seven of them? Write \(f^{(r)}(n;s,k)\) for the maximum
number of distinct \(r\)-sets on \(n\) vertices with no \(k\) spanning
at most \(s\) vertices. This is one less than the forcing threshold
in the original papers of Brown, Erd\H{o}s and S\'os~\cite{BES,SEB}.
We write \([s]=\{1,\ldots,s\}\).

\begin{theorem}\label{thm:main}
\(\displaystyle \pi(8)=\lim_{n\to\infty}f^{(3)}(n;10,8)/n^2=3/16.\)
\end{theorem}

This proves Conjecture~1.3 of Pikhurko and Sun~\cite{PS}, whose
Theorem~1.2 gives the lower bound. For the finite upper bound we
impose the usual additional sparsity conditions. Call a triple system
\emph{reduced}, or \(\G\)-free, if every eight edges span at least
eleven vertices and every \(j\) edges, \(1\le j\le7\), span at least
\(j+2\) vertices. Thus \(\G\) forbids the original eight-edge
configuration and the smaller configurations on at most \(j+1\)
vertices.

\begin{theorem}\label{thm:finite}
Every reduced triple system \(G\) on \(n\) vertices satisfies
\(\displaystyle e(G)\le\frac38\binom n2\).
In particular, \(e(G)<3n^2/16\) for \(n\ge1\).
\end{theorem}

The extra hypotheses matter for small \(n\). The four triples on
four vertices evade the eight-edge prohibition yet exceed
\((3/8)\binom42=9/4\). Delcourt and
Postle~\cite[Theorems 1.2 and 2.1]{DP} showed that the extra
hypotheses do not change the limiting density. We give quantitative
and structural forms of the passage to reduced systems below.

\subsection{The cost of a finite template}

Write \(V(D)=\bigcup_{e\in D}e\) for the support of a set of edges,
and call \(D\) \emph{tight} if \(|V(D)|=|D|+2\). For \(1\le j\le7\)
let
\[
 P_j(G)=\bigcup_{\substack{D\subseteq E(G)\ {\rm tight}\\1\le |D|\le j}}
                  \binom{V(D)}2,\qquad p_j(G)=|P_j(G)|.
\]
Thus \(P_1(G)=\sh G\) is the ordinary two-shadow. Throughout this
paper the subscript in \(P_j\) is an upper bound. We allow isolated
vertices and write \(e(G)=|E(G)|\).

Why count these pairs? For any fixed nonempty reduced \(G\), the
packing theorem of Glock, Joos, Kim, K\"uhn, Lichev and
Pikhurko~\cite[Theorem 3.1]{GJKKLP} gives
\begin{equation}\label{eq:packing}
 \liminf_{n\to\infty}\frac{f^{(3)}(n;10,8)}{n^2}
     \ge \frac{e(G)}{2p_4(G)} .
\end{equation}
Indeed, take \((r,t,k)=(3,2,8)\) and the graph on \(V(G)\) with edge
set \(P_4(G)\). It contains the shadow and has non-edge girth greater
than four, since every \(j\)-edge configuration on at most \(j+2\)
vertices, \(1\le j\le4\), is tight. This is also the formulation in
\cite[Theorem 3.1]{PS}. In this application \(G\) is a template whose
order may depend on the desired accuracy.

\begin{theorem}\label{thm:profile}
For \(j\in\{4,5\}\), every sufficiently large integer \(m\) and
\(r\in\{0,1,2\}\),
\[
 \min_{\substack{G\ {\rm reduced}\\ e(G)=3m+r}}p_j(G)
     =8m+3r+\ceil{2\sqrt m}.
\]
For \(r=0\) and \(m\) a sufficiently large square the minimizer is
unique up to isomorphism and isolated vertices.
\end{theorem}

The extremal construction uses the three-edge system of
Pikhurko and Sun~\cite[Section 3]{PS}
\begin{equation}\label{eq:R}
 R(x;y,z;a,b)=\{xab,ayz,byz\}.
\end{equation}
We abbreviate sets by concatenating their vertices. Call \(x\) the
centre, \(y,z\) the endpoints and \(a,b\) the labels. The eight
shadow pairs leave two \emph{gaps}, \(xy,xz\). Use one common centre
and take the endpoint pairs from a balanced complete bipartite graph,
with fresh labels for each edge. This gives a deterministic alternative
to the path selection in~\cite[Lemmas 3.2 and 3.5]{PS}.
For \(m\) a square the two sides have size \(\sqrt m\).
We describe the minimizers for other \(m\) when \(r=0\) in
Section~\ref{sec:exact}. There we also prove a stability bound.
If the pair count exceeds the minimum by \(s\ge1\), deleting
\(O(s^2)\) edges suffices to recover a construction with one centre.
The exponent two is best possible.

The next result explains why the formula stops at five. Two copies
of \(R\) sharing a gap already witness all the pairs on eight vertices
with six edges. In particular many pairs between their labels and
endpoints have to be counted.
\begin{theorem}\label{thm:six}
There is an absolute \(c>0\) such that, for every reduced \(G\)
with sufficiently many edges,
\[
 p_6(G)\ge \tfrac83 e(G)+c\,e(G)^{5/6}.
\]
Consequently for some \(c'>0\) and all sufficiently large \(n\),
\[
 f^{(3)}(n;10,8)\le \tfrac38\binom n2-c'n^{5/3}.
\]
\end{theorem}

There is also a deletion question. Can one obtain the additional
sparsity conditions in the reduction by deleting \(o(n^2)\) edges
from \emph{every} system? This is the eight-edge case of
\cite[Problem 3.3]{GJKKLP}. Let \(\tau(n)\) be the maximum, over
ordinary \((10,8)\)-free systems on \(n\) vertices, of the minimum
number of edges one must delete to obtain a reduced system.

\begin{theorem}\label{thm:deletion}
\(\displaystyle f^{(7)}(n;18,3)-O(n)\le \tau(n)
 \le f^{(5)}(n;12,3)+O(n).\)
In particular \(\tau(n)=o(n^2)\) and \(\tau(n)=n^{2-o(1)}\).
\end{theorem}

We identify the cost up to \(O(n)\) with a packing problem for copies
of the Fano plane with a line removed. The two asymptotic assertions
follow from Erd\H{o}s, Frankl and R\"odl~\cite[Theorem 1.7]{EFR}.
In particular a uniform power saving in this deletion question is
impossible even though the extremal number itself has the power
saving in Theorem~\ref{thm:six}.

\subsection{Related work and proofs}

For \(\pi(k)=\lim_{n\to\infty} f^{(3)}(n;k+2,k)/n^2\), the values
at \(k=2,3,4\) are respectively \(1/6,1/5,7/36\)
\cite{BES,SEB,Glock,GJKKLP}. Glock, Kim, Lichev, Pikhurko and
Sun~\cite{GKLPS} proved \(\pi(5)=\pi(7)=1/5\) and
\(\pi(6)=61/330\). Delcourt and Postle~\cite{DP} established
existence for all \(k\ge2\), and Shangguan~\cite{Sh} treated higher
uniformities. Pikhurko and Sun~\cite[Theorem 1.1]{PS} determined
the eight-edge density for all uniformities at least four.
Chao, Huang and Liu~\cite[Theorem 1.1]{CHL} proved
\(\pi(k)=1/5\) for all odd \(k\ge3\). The even values already
differ at \(k=4,6\). For eight edges, Bodn\'ar,
Pikhurko, Sun, Wang and Zeng~\cite[Theorem 1.2]{BPSWZ} obtained
\(\pi(8)\le5053/26544\) by a linear program on clusters.

Independently and contemporaneously, Liu and Wang~\cite{LW} and the
author of~\cite{Wmatch} also obtained the density in
Theorem~\ref{thm:main}. Liu and Wang proved
\(3p_4(G)\ge8e(G)+4q\) for any maximal packing of \(q\) edge-disjoint
tight fours. The research note~\cite{Wmatch} gives a different
matching certificate. The subsequent notes~\cite{Wfive,Wblocks}
derive an \(n^{5/3}\) deficit for the ordinary problem with explicit
constants. We use the four-edge decomposition of~\cite{LW,Wfive},
the choice of blocks in~\cite[Section 1]{Wfive} and the path count
of~\cite[Section 3]{Wfive}. We include the arguments we need.

One difficulty in Theorem~\ref{thm:profile} is that the number of
vertices is unrestricted. A single centre can support almost all
the triples. We first show that this concentration is necessary for
a nearly optimal template. We then bound the number of extra
endpoints that can be hidden in a tight four. A
six-vertex argument and the integrality of the remaining pair count
give the exact rounding in all three residue classes. In
Theorem~\ref{thm:six} we count only pairs witnessed by six or fewer
edges, using the number of distinct endpoint pairs in place of the
ambient order.

Sections~\ref{sec:group}--\ref{sec:delete} give proofs without
computer enumeration. Appendices~\ref{sec:claims}--\ref{sec:verification}
give an independent proof of
Theorem~\ref{thm:finite} by a maximal matching on six exact pairs of
claim sets. This is the proof formalized in Lean~4. The verification
scope is specified in Appendix~\ref{sec:verification}.

\section{A decomposition with a remainder term}\label{sec:group}

Fix a reduced \(G\). Two edge-disjoint tight sets with total size at
most seven meet in at most two vertices, by applying reducedness to
their union. With total size eight they meet in at most one vertex.
More generally, edge-disjoint tight sets all containing a given
pair in their supports cannot have sizes summing to eight. Their
union would span at most ten vertices.

Choose a maximum family of edge-disjoint tight four-edge sets,
called \emph{blocks}. Subject to this, maximize the number of blocks
containing a tight three, as in~\cite{Wfive}. Denote their six-vertex
supports by \(X_Q=V(Q)\). The sets \(\binom{X_Q}2\) are pairwise
disjoint. Let \(H\) consist of the remaining edges. It has no tight
four. We recall the grouping of~\cite[Claims 1--3]{LW}.

\subsection{The groups in the remainder}

Join two triples of \(H\) when they share a pair. Each connected
component has at most three triples, since four in connected order
would span at most six vertices. Different components have disjoint
shadows. A two-edge component \(ayz,byz\) is a \emph{diamond} with
tip pair \(ab\). If a triple covers its tip pair, this triple forms
a singleton component. Indeed, a neighbour of the covering triple
would complete a tight four with the diamond. Two diamonds in
different components cannot have the same tip pair for the same
reason.

Group each singleton \(S\) with all \(k\) diamonds whose tip pairs
it covers, \(0\le k\le3\). The group has \(1+2k\) edges and
\(3+5k\) shadow pairs. For \(k=1\) it is exactly the system \(R\)
in~\eqref{eq:R}. Call these groups \emph{copies} in what follows.
The other groups are the remaining diamonds and the three-edge
components, each taken separately. Let \(g\) be the number of copies
and \(h\) the number of edges in all other groups of \(H\).

We use two sets of pairs outside \(\sh H\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let \(A\) consist of the tips of the remaining diamonds and
two tip pairs from each three-edge component. For the latter, order
its triples so that each new one meets a previous one in a pair.
Each adds one new vertex. The first two triples give one tip pair,
and the last triple with a neighbour gives another, containing the
new vertex. The old pair of vertices in the last triple lies in
its neighbour, so it cannot be the first tip pair. Thus neither
tip pair is covered in the component. An outside covering triple
would give a tight four. The component has seven
shadow pairs. Tip pairs from different components are distinct by
the four-edge prohibition.
\item For a singleton with \(k\ge2\), take the two gaps from each
choice of one of its diamonds and put all \(2k\) pairs in \(B\).
The diamonds have disjoint exterior vertices, by reducedness on
five edges. Each gap has witnesses of sizes three and five in the
group, using a second diamond for the latter. A covering edge in
\(H\) would give a tight four with the three-edge witness. The
\(3+5\) prohibition makes these pairs distinct across groups and
keeps them disjoint from the gaps of copies.
\end{enumerate}

Every gap of a copy lies outside \(\sh H\), again by the four-edge
prohibition. Let \(U\) consist of the distinct gaps of copies that
belong neither to \(A\) nor to any \(\binom{X_Q}2\). Call a block
marked if its support contains a gap of a copy or a pair in \(B\).
Write \(q_1,q_0\) for the numbers of marked and unmarked blocks
and put \(q=q_0+q_1\). Thus \(e(G)=3g+h+4q\).

\begin{lemma}\label{lem:account}
With \(D=p_4(G)-8e(G)/3\) we have
\begin{equation}\label{eq:budget}
 D\ge |U|+\frac{28}{9}q_1+\frac43 q_0+\frac{h}{54}.
\end{equation}
\end{lemma}

\begin{proof}
Give each shadow pair of \(H\) weight \(3\), each member of \(A\)
weight \(5/3\) and each member of \(B\) weight \(2/5\), adding the
weights in case of overlap. All weights are at most three. The
choice gives a strict surplus for every group except a copy.
Indeed, after subtracting eight per edge, a remaining diamond has
surplus \(2/3\), and a three-edge component has surplus \(1/3\).
For a singleton with \(k\) diamonds the surplus is
\[
 3(3+5k)-8(1+2k)+\tfrac{4k}5\,\mathbf1_{\{k\ge2\}}
  =\begin{cases}1&k=0,\\0&k=1,\\3/5&k=2,\\2/5&k=3.\end{cases}
\]
Thus the initial weight is at least \(8e(H)+h/18\).

To restore a block \(Q\), raise all fifteen weights on \(X=X_Q\) to three.
We must bound the weight already there. We adapt~\cite[Claim 4]{LW}.
For \(j=1,2,3\), any \(j\) edges of \(H\) use at least \(j\)
vertices outside \(X\), and any four use at least five. Hence at
most three edges meet \(X\) twice. A pair of \(A\) in \(X\) has a
diamond witness \(auv,buv\) with \(a,b\in X\) and \(u,v\notin X\).
There is at most one such pair. Two edge-disjoint witnesses use at most
four exterior vertices, and two sharing an edge would use just two
exterior vertices for three edges. If two edges meet \(X\) twice,
there is no such witness, since it would be disjoint from both.

For an unmarked block the old weight on \(X\) is therefore at most
nine. For a marked block, a three-edge witness of the mark meets
\(X\) in exactly the marked pair. No edge of this witness covers
that pair. An edge of \(H\) meeting \(X\) twice would now complete
eight edges on at most ten vertices. Thus there is no shadow pair
of \(H\) on \(X\).

At most five pairs of \(B\) lie on \(X\). Indeed, if \(Q\) contains
a tight three, its ten pairs avoid \(B\) by the five-edge witnesses.
Otherwise a pair of \(B\) covered by an edge of \(Q\) would allow
us to replace \(Q\) by that edge and the three-edge witness in
\(H\), improving the tie choice. In this latter case the components
of \(Q\) under pair intersection have size at most two, so its
shadow has at least ten pairs. This proves the assertion in both
cases. A marked block thus has old weight at most \(5/3+5(2/5)=11/3\).

After paying \(32\) for the four edges, the gain is at least
\(45-32-9=4\) per unmarked block and \(45-32-11/3=28/3\) per marked
block. Finally, the pairs in \(U\) still have zero weight. Raise
each to three. All pairs used belong to \(P_4(G)\). Comparing with
\(3p_4(G)\) and dividing by three proves~\eqref{eq:budget}.
\end{proof}

In particular \(8e(G)\le3p_4(G)\le3\binom n2\), proving
Theorem~\ref{thm:finite}. Also, deleting at most \(54D\) edges
leaves copies with disjoint shadows in a system with no tight four.

\section{The minimum number of witnessed pairs}\label{sec:exact}

\subsection{A construction from a triangle-free graph}

For a simple graph \(L\), take a new centre \(x\). For each edge
\(yz\) of \(L\) take two new labels \(a,b\), private to this edge,
and put in the copy \(R(x;y,z;a,b)\). Denote the resulting system
by \(T(L)\). We ignore isolated vertices when identifying such
systems. In counting supports, an endpoint edge is an edge \(yz\)
of \(L\) used by a selected triple \(ayz\) or \(byz\).

\begin{lemma}\label{lem:template}
If \(L\) is triangle-free with \(m\) edges and \(s\) nonisolated
vertices, then \(T(L)\) is reduced and
\(p_4(T(L))=p_5(T(L))=8m+s\).
\end{lemma}

\begin{proof}
Take \(j\le8\) edges, \(j\ge1\), and let \(i\) be the number of
copies taken in full. They use, together with the partially used
copies, at least \(j-i\) labels. Each partial copy contributes at
least as many labels as edges taken from it, with a strict gain
if only \(xab\) is taken.

If \(i=0\) and at least two copies occur, the support has size at
least \(j+3\). Indeed, two distinct endpoint edges use at least
three vertices, one endpoint edge together with a centre triple
uses at least three nonlabels, and centre triples alone use
\(2j+1\) vertices. If \(i=1\), the full copy supplies three
nonlabels and each other copy either uses a nonlabel outside the full copy
or gives a strict gain in the label count. Thus here too a set
meeting another copy spans at least \(j+3\) vertices. Within one
copy the required bounds hold directly.

For \(i=2\), we have at least four nonlabels, hence at least \(j+2\)
vertices. Equality at \(j=8\) would require two adjacent endpoint
edges and a further endpoint edge on their three vertices. This
would be a triangle. Indeed, a partial copy with no endpoint edge
gives a strict gain. This proves reducedness. All tight sets of size
at most five lie in single copies. Their shadow pairs contribute
\(8m\), and their gaps contribute the \(s\) pairs from \(x\) to
the nonisolated vertices.
\end{proof}

Put \(K=\ceil{2\sqrt m}\). A balanced complete bipartite graph on
\(K\) vertices has \(\lfloor K^2/4\rfloor\ge m\) edges. Choose any
\(m\) of them. No vertex is isolated since
\(\lfloor(K-1)^2/4\rfloor<m\). Add \(r\) triples on disjoint new
vertex sets to \(T(L)\). Their contribution to \(p_5\) is \(3r\),
as an edge set meeting two disjoint systems has excess at least
four for sizes at most eight. This proves the upper bound in
Theorem~\ref{thm:profile}.

\subsection{Concentration at one centre}

We return to the notation of Section~\ref{sec:group}. At each \(x\)
form the graph \(L_x\) whose edges are the endpoint pairs of copies
centred at \(x\). These pairs are distinct even across centres, since
the copies have disjoint shadows. Each \(L_x\) is triangle-free
\cite[Section 3]{Wfive}. Indeed, the copies for two adjacent edges
use eight vertices in all, and the diamond of a third edge closing
the triangle would add at most two vertices.

\begin{lemma}\label{lem:concentration}
Along any sequence of reduced systems with \(e=e(G)\to\infty\) and
\(D\le 2\sqrt{e/3}+o(\sqrt e)\), one has
\[
 D\sim 2\sqrt{e/3},\qquad q+h=o(D).
\]
There is a centre \(x\) incident with all but \(o(D)\) pairs of
\(U\), and all but \(o(e)\) edges lie in copies centred at \(x\).
\end{lemma}

\begin{proof}
First set aside every copy with a gap covered by an edge of a
block. There are \(O(D)\) such copies, by the following observation
from~\cite[Section 2]{Wfive}. No copy has both gaps covered. The
block covering one meets the copy in exactly that pair, and a
second covering edge would extend their tight seven to eight.
Moreover, the other gaps of the copies set aside are distinct.
Two copies sharing such a gap meet in exactly that pair and form
a tight six. Their covered gaps are distinct. Two covering edges
would give eight edges on at most ten vertices, and one covering
both would lie entirely in the tight six, violating reducedness.
The total number of different gaps is at most
\(|U|+|A|+15q=O(D)\) by Lemma~\ref{lem:account}.

Let \(d_v\) count the nonisolated vertices in the remaining \(L_v\).
Every gap contributes to at most two such counts, whence
\(\sum_v d_v=O(D)\). By Mantel's theorem,
\[
 e/3\le \tfrac14\sum_v d_v^2+O(D).
\]
In particular \(D\to\infty\). Gaps in \(A\) have multiplicity at
most one among all copies, since two copies and the tip witness
would give \(3+3+2=8\). Discard also the copies using \(A\), at
cost \(O(h)\), and use \(d_v\) for the resulting counts. The last
two estimates still hold.

For a fixed \(k\), take the \(k\) largest counts in decreasing
order. Pairs of \(U\) are counted at most once apart from pairs
within these \(k\) centres. A marked block containing just one
of the centres contributes at most three, since at least two
of the other five vertices lie in an edge with the centre and
covered gaps were set aside. At most \(\binom k2\) blocks contain
two or more of the centres. Thus
\begin{equation}\label{eq:largest}
 \sum_{i\le k}d_i\le |U|+3q_1+O(k^2)
 \le D-q_1/9-4q_0/3-h/54+O(k^2).
\end{equation}
The tail satisfies \(\sum_{i>k}d_i^2=O(D^2/k)\), since
\(d_{k+1}=O(D/k)\). On the other hand
\(\sum_i d_i^2\ge 4e/3-O(D)\ge (1-o(1))D^2\).
Using \(\sum_{i\le k}d_i^2\le d_1\sum_{i\le k}d_i\) and first
letting \(e\), then \(k\), tend to infinity gives \(d_1\sim D\),
\(q+h=o(D)\) and \(\sum_i d_i^2\sim D^2\). The estimates for \(e\)
give \(D\sim 2\sqrt{e/3}\). Only \(o(D)\) of the gaps at the first
centre can now lie on blocks, and the other centres account for
\(o(D^2)\) copies.
\end{proof}

\subsection{The cost of endpoints on a block}

For the last unit of rounding we have to put back the copies with
a covered gap. We use the following restriction at a fixed centre.

\begin{lemma}\label{lem:petals}
Fix \(x\in X_Q\). Let \(S\) consist of those \(u\in X_Q\setminus
\{x\}\) for which \(xu\) is a gap of at least two copies centred at
\(x\). If \(|S|>2\), every vertex has at most one neighbour in
\(S\) in \(L_x\).
\end{lemma}

\begin{proof}
Suppose \(y\) has neighbours \(u,v\in S\). The two corresponding
copies span eight vertices, including \(x,u,v\). Every two edges of
\(Q\) must therefore contain all three vertices of
\(X_Q\setminus\{x,u,v\}\) in their union. Each of these three
vertices has degree at least three in \(Q\). The twelve incidences
force their degrees to be three and all other degrees to be one.
One edge must consist of the three degree-three vertices, since
the other vertices have only three incidences in total. Each of
the remaining edges contains one degree-one vertex and two
degree-three vertices. The edge through \(x\) and the first edge
thus form a diamond containing \(x\) and all three degree-three
vertices. None of these three can be in \(S\), by \(2+3+3=8\).
This leaves only \(u,v\).
\end{proof}

\subsection{Stability and rounding}

\begin{proposition}\label{prop:stability}
Write \(\rho=\max\{1,D-2\sqrt{e/3}\}\), where \(e=e(G)\).
By deleting \(O(\rho^2)\) triples from any reduced \(G\) one obtains
\(T(L)\) for some triangle-free \(L\), up to isolated vertices.
The exponent two cannot be decreased.
\end{proposition}

\begin{proof}
It suffices to work along sequences with \(e\to\infty\) and
\(\rho=o(\sqrt e)\). Indeed, any sequence on which the minimum
deletion cost divided by \(\rho^2\) tends to infinity has these
properties, since we can always delete all edges.
Use the centre \(x\) of Lemma~\ref{lem:concentration}.
Write \(b\) for the number of pairs in \(U\) containing \(x\), put
\(a=|U|-b\), and set \(t=a+q+h=o(D)\).

We claim
\begin{equation}\label{eq:refine}
 e/3\le (b+2q_1)^2/4+O(t^2+t).
\end{equation}
For this count start again with all copies. Those with a gap in
\(A\) cost \(O(h)\). A copy centred away from \(x\) has a gap
avoiding \(x\). There are at most \(a+15q\) such gap pairs left.
For each possible centre \(v\ne x\) let \(s_v\) be their number
at \(v\). At most one further gap \(vx\) is possible, so these
centres contribute at most \(\sum_{v\ne x}\binom{s_v+1}2=O(t^2+t)\)
copies.

At \(x\) ignore copies using a gap on a block that occurs only
once at \(x\), losing at most \(5q_1\) copies. The remaining
endpoint graph has at most \(b\) vertices from \(U\) and at most
five more per marked block through \(x\). These latter vertex
sets are disjoint. Suppose \(s\) of the sets have at most two
vertices. On them and the first \(b\) vertices there are at most
\((b+2s)^2/4\) edges. Each larger set sends at most \(b\) edges to
the first \(b\) vertices by Lemma~\ref{lem:petals}. There are
\(O(q_1^2)\) edges entirely among the block vertices. Now
\((b+2s)^2/4+(q_1-s)b\le(b+2q_1)^2/4\), proving~\eqref{eq:refine}
after adding the \(h+4q\) edges outside copies.

Set \(u=D-b-2q_1\). By~\eqref{eq:budget},
\[
 u\ge a+\tfrac{10}9q_1+\tfrac43q_0+h/54\ge t/54 .
\]
Subtract \((D-u)^2\) from \((D-\rho)^2\le4e/3\) and
apply~\eqref{eq:refine}. We obtain
\[
 (u-\rho)(D-\rho+b+2q_1)\le O(t^2+t).
\]
Since \(b\sim D\) by Lemma~\ref{lem:concentration},
\(t/54\le u\le\rho+o(1)t\), so \(t=O(\rho)\). The count
in~\eqref{eq:refine} leaves only \(O(\rho^2)\) edges outside
copies centred at \(x\). All copies at \(x\) together form \(T(L_x)\).
Indeed the pairs from \(x\) to labels are distinct shadow pairs,
whereas those to endpoints lie outside \(\sh H\).

For sharpness take the disjoint union of \(T(K_{k,k})\) and
\(T(K_{s,s})\), where \(s\to\infty\) and \(s=o(k)\).
Here \(D=2k+2s\), \(e=3(k^2+s^2)\) and \(\rho\sim2s\).
A nonempty construction with one centre is connected on its
support. At least \(3s^2\) deletions are needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
It suffices to prove the lower bound for \(p_4\). Suppose there are
counterexamples with \(m\to\infty\). We include the equality case
when \(r=0\) and \(m\) is a square. Set \(K=\ceil{2\sqrt m}\).
In the former case integrality gives \(D\le K-1+r/3\), and in the
latter \(D=2\sqrt m\). Thus \(\rho=O(1)\). Use \(x,a,b,t,u\) as
in the proof of Proposition~\ref{prop:stability}, so \(t=O(1)\).
Since \((D-r/3)^2\le4m=4e/3-4r/3\) for large \(m\),
subtracting \((D-u)^2\) and using~\eqref{eq:refine} gives
\[
 (u-r/3)(D-r/3+b+2q_1)\le O(1).
\]
Thus \(u\le r/3+o(1)\), hence \(u\le r/3\) since \(3u\) is
integral. From \(u\ge a+10q_1/9+4q_0/3+h/54\) it follows that
\(q=a=0\) and \(3D-3b\le r\).

We finish the small remainder explicitly. Let \(m_i\) count the
singletons with \(i\) diamonds for \(i=2,3\), and put
\(d=h-5m_2-7m_3\). The other \(d\) edges supply at least \(3d\)
pairs in their shadows and selected tips, of which at most \(2d/3\)
are tips. Counting these pairs, the shadows of the singleton groups,
\(U\), and then the members of \(B\) not already counted, gives
\begin{equation}\label{eq:remaining}
 3D-3b\ge d-m_2-2m_3+
          3\max\{0,4m_2+6m_3-2d/3\}.
\end{equation}
As a function of \(d\) the right side is minimized at
\(d=6m_2+9m_3\), with value \(5m_2+7m_3\). Thus \(m_2=m_3=0\)
and \(h=d\le r\). Since \(e=3g+h\), we have \(h=r\) and \(g=m\).

At most one pair of \(A\) remains. If a copy uses it, its other
gap belongs to \(U\) and cannot occur in a second copy. Otherwise
the two copies form a tight six, and the two edges witnessing the
tip meet its support in a pair, giving eight edges on at most ten
vertices. All copies using only \(U\) are centred at \(x\), as
both their gaps contain \(x\). Hence \(m\le b^2/4\) by Mantel's
theorem if no copy uses \(A\), and \(m\le1+(b-1)^2/4\le b^2/4\)
for large \(b\) otherwise. In the counterexample case \(b\le K-1\)
by \(3D-3b\ge r\), a contradiction.

For square \(m\) at equality, \(h=0\), \(b=2\sqrt m\), and
Mantel's equality case forces the balanced complete bipartite
graph. All copies lie at \(x\), giving the claimed uniqueness.
Since \(p_5\ge p_4\), the same conclusion holds for \(p_5\).
\end{proof}

\begin{proposition}\label{prop:boundary}
Let \(m\) be sufficiently large, \(K=\ceil{2\sqrt m}\), and
\(m_0=\lfloor(K-1)^2/4\rfloor\). For \(3m\) edges every minimizer of
\(p_4\) or \(p_5\) is \(T(L)\) for a triangle-free graph on \(K\)
vertices, with the following exception. If \(m=m_0+1\), there are
also minimizers of other forms. In each of these, deleting three
triples leaves the construction from the balanced complete
bipartite graph on \(K-1\) vertices.
\end{proposition}
\begin{proof}
In either case \(D=K\). Again \(t=O(1)\). Comparing
\((D-1)^2<4m\) with~\eqref{eq:refine} gives \(u\le1+o(1)\), so
\(u\le1\) by integrality. Thus \(q=0\). If \(u=0\) all copies
are centred at \(x\) and \(h=0\), as desired.

Suppose \(u=1\), so \(b=K-1\). If \(a=1\), then \(h=0\).
Only one copy can use the gap \(vw\) avoiding \(x\). If its other
gap is \(xv\), another such copy would repeat the shadow pair
\(xw\) or use it as a gap, and likewise with \(v,w\) exchanged.
If \(a=0\), then
\eqref{eq:remaining} gives \(5m_2+7m_3\le3\), hence \(h=d\le3\).
As \(3\mid h\) and \(b\) endpoints can support only \(m_0\) copies
at \(x\), we must have \(h=3\). At most two copies can use \(A\).
No copy can use two pairs of \(A\), since both would come from
one three-edge component meeting the copy in at least three
vertices. If any copy uses \(A\), its other gap is private to it
as in the preceding proof, giving
\(m-1\le 2+(b-1)^2/4<m_0\) for large \(b\), a contradiction.

In both cases we are left with \(m-1\) copies at \(x\) on at most
\(b\) endpoints. Thus \(m-1=m_0\), and Mantel's equality case
applies. Conversely, at this boundary adjoining three disjoint
triples on fresh vertices to that construction gives the minimum
\(8m_0+K-1+9=8m+K\) for both counts.
\end{proof}

\section{Pairs witnessed by six edges}\label{sec:paths}

The following count uses the same-centre part of the path argument
in~\cite[Section 3]{Wfive}. We keep track of which pairs pay for
the paths. All of them have witnesses of size at most six.

\begin{lemma}\label{lem:paths}
Let \(J\) be the union of the \(g\) copies in \(H\), and let
\(Z=P_6(J)\setminus\sh J\). Then \(|Z|=\Omega(g^{5/6})\).
\end{lemma}
\begin{proof}
Write \(\ell=|Z|\) and suppose \(g>0\). Every gap belongs to \(Z\).
Consider the endpoint graphs \(L_x\). There are at most \(2\ell\)
nonisolated vertex occurrences over these graphs, since a gap \(xy\)
can be used with either centre. In each graph iteratively delete
vertices of degree less than \(s=g/(4\ell)\). At least \(g/2\) edges
survive in total. We may assume \(s\ge2\), since otherwise
\(\ell>g/8\).

Fix a surviving vertex \(z\) in the graph at \(x\). There are at
least \(s(s-1)\) ordered paths \(z,y,w\) of length two starting at
\(z\) in this graph. For each such path, let \(a,b\) be the labels
on \(yw\). The copies on \(zy,yw\) meet precisely in \(x,y\).
Their six edges witness \(za,zb\). At most one of these pairs
is covered in \(J\). Indeed, two covering edges would give eight
edges on at most ten vertices, and a single edge covering both
would give seven on eight. The covering edges would be external
to the two copies.

These paths give distinct neighbours of \(z\) in \(Z\). Different
last edges have disjoint labels because the pairs from \(x\) to
those labels lie in disjoint shadows. A last edge can be traversed
in only one direction from \(z\), by triangle-freeness. Finally
the surviving endpoint edges are distinct over all centres. Hence
at least \(\sqrt g\) distinct vertices occur as their endpoints.
Summing degrees in \(Z\) only once per vertex gives
\[
  2\ell\ge\sqrt g\,s(s-1)\ge \frac{g^{5/2}}{32\ell^2}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
Write \(D_6=p_6(G)-8e(G)/3\). Since \(D_6\ge D\), deleting at most
\(54D_6\) edges gives \(J\), whose shadow has size \(8g\). Consequently
\[
 |Z|\le p_6(G)-8g=D_6+\tfrac83(e(G)-3g)\le145D_6 .
\]
If \(54D_6\ge e(G)/2\) the result follows directly. Otherwise
\(g\ge e(G)/6\) and Lemma~\ref{lem:paths} proves the first assertion.

For the passage to ordinary systems we give the deletion estimate
from~\cite[Section 4]{Wfive}, related to the reductions
in~\cite{DP,Sh}. Put \(B(n)=\frac38\binom n2\).
For a reduced system on \(n\) vertices the first assertion gives
\(B(n)-e(G)\ge c_0 n^{5/3}\) for all large \(n\) and some \(c_0>0\),
by separating \(e(G)<B(n)/2\) from the other case.

In a nonreduced ordinary system choose \(j\le7\) largest such that
\(j\) edges have support \(X\) of size \(s\le j+1\). We have
\(4\le s\le8\). Every further edge meets \(X\) at most once,
and for \(j=7\) none meets it. Removing \(X\) from those meeting
it once gives a forest on the \(n-s\) other vertices. In fact a
connected set of \(8-j\) projected edges adds at most \(9-j\)
vertices, which is impossible. A shorter cycle, including a
parallel pair, contradicts maximality of \(j\). Thus deleting \(X\)
costs at most \(7+n-s\) edges. For all sufficiently large \(n\),
uniformly in \(s\),
\[
 B(n)-B(n-s)-(7+n-s)\ge n/3
       \ge c_0\bigl(n^{5/3}-(n-s)^{5/3}\bigr).
\]
Choose a constant \(C\) to cover the finitely many smaller orders.
Induction gives \(e(G)\le B(n)-c_0n^{5/3}+C\) for every ordinary
system. Decreasing the constant \(c_0\) gives the claim.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The upper bound follows from Theorem~\ref{thm:six}.
For every positive square \(m\), Lemma~\ref{lem:template}
and~\eqref{eq:packing} give
\[
 \liminf_{n\to\infty}f^{(3)}(n;10,8)/n^2
 \ge\frac{3m}{16m+4\sqrt m}.
\]
Let \(m\) tend to infinity. Alternatively, the lower bound follows directly
from~\cite[Theorem 1.2]{PS}.
\end{proof}

\section{The cost of imposing reducedness}\label{sec:delete}

We now keep the vertex set fixed. A triple system is \emph{linear}
if two distinct edges meet in at most one vertex. A linear set of
six triples on seven vertices covers eighteen pairs. The three
uncovered pairs form a triangle by degree parity. Adding that triple completes a Steiner triple system of
order seven, the Fano plane. Write \(F^-\) for the six triples
before completion.

Consider a family of seven-sets meeting pairwise in at most one
point, each carrying a copy of \(F^-\). A \emph{triangle} of
seven-sets consists of three sets whose pairwise intersections
are three distinct points. At each of the three sets, call the pair
of intersection points \emph{covered} if a triple of its copy of
\(F^-\) contains the pair. Let \(M(n)\) be the largest number of
seven-sets on \(n\) vertices in such a family subject to the rule
\begin{equation}\label{eq:turn}
 \text{in each triangle, at most one of the three pairs is covered.}
\end{equation}

\begin{proposition}\label{prop:deletion}
\(M(n)\le\tau(n)\le M(n)+O(n)\).
\end{proposition}

\begin{proof}
We first isolate the obstructions. The linear-cost part of the
argument specializes the block deletion of~\cite[Definition 2.2
and Theorem 2.3]{CHL}. We include the details. For each
\(j\in\{3,4,5,7\}\) remove all edges of a maximal edge-disjoint
family of \(j\)-edge sets on at most \(j+1\) vertices. Do the same
for the six-edge sets on at most seven vertices that contain a
diamond. Each family has size \(O(n)\), as follows.

\begin{itemize}[leftmargin=1.6em,itemsep=2pt,topsep=3pt]
\item Three members for \(j=3\) cannot share a vertex. Take two
members and two edges through that vertex from the third, giving
eight edges on at most \(4+3+3\) vertices. Every vertex in three
triples on four vertices belongs to at least two of them.
\item Two members for \(j=4\) already give eight edges on at most
ten vertices. For \(j=7\) a single further edge meeting the support
is impossible.
\item Five triples on at most six vertices contain three on at most
five. Indeed, they contain a diamond, since a linear system on six
vertices has maximum degree two. If no remaining triple meets the
diamond support twice, the three remaining triples share the two
outside vertices. Choose one such three-edge witness in each member.
Its support avoids every other member, by \(5+3=8\).
\item For six edges the chosen diamond likewise avoids all other
members, by \(6+2=8\).
\end{itemize}

Only copies of \(F^-\) can now violate reducedness. Six edges on
at most six vertices would contain five on at most six. Let \(X\)
support one of the copies. No external edge meets \(X\) twice,
since seven edges on eight vertices have been excluded. Two
external edges meeting \(X\) once must be disjoint outside \(X\),
by the eight-edge condition.

The remaining copies are edge-disjoint. If two shared an edge, the
other five edges of the second would all meet that edge, since
any two lines of the Fano plane meet. Some edge of the second copy would be external.
Each of its two exterior vertices has degree at least two in that
copy. The second edge through such a vertex is also external and
meets \(X\), contradicting disjointness outside \(X\).
Distinct copies also have supports meeting at most once. Otherwise
two edges of the second covering two common vertices between them
would add at most three vertices to \(X\). Finally, a triangle
violating~\eqref{eq:turn} gives the six edges of the third copy
and one covering edge from each of the other two, again on at most
ten vertices. Deleting one edge from each remaining copy now
proves the upper bound.

Conversely, take a family satisfying~\eqref{eq:turn}. Its union of
triples is linear. We show that any eight triples span at least
eleven vertices. Suppose they come from \(t\) seven-sets, contributing
\(j_1,\ldots,j_t\) triples with supports \(X_1,\ldots,X_t\).
The supports satisfy the following bounds.
\[
\begin{array}{c|rrrrrr}
j&1&2&3&4&5&6\\ \hline
\text{lower bound for }|X_i|\ (j_i=j)&3&5&6&6&7&7 .
\end{array}
\]
These follow from linearity and the facts that three Fano lines
use at least six points and every point of \(F^-\) has degree at
least two.

To count the loss from overlaps, for each point in several \(X_i\)
join its indices by a tree. The resulting graph on \([t]\) is simple
and has precisely \(\sum_i|X_i|-|\bigcup_iX_i|\) edges. A triangle uses three distinct intersection points. Indeed, if
two of its edges came from the same point, linearity would force
the third to come from that point too, contrary to acyclicity. Thus no triangle has two indices with \(j_i=1\), by
\eqref{eq:turn}. If \(b\) indices have \(j_i>1\), deleting edges
among them gives a triangle-free graph. The loss is bounded by
\[
 \min\left\{\binom t2,\ \lfloor t^2/4\rfloor+\binom b2\right\}.
\]
For clarity, the smallest lower bounds for the union obtained by
subtracting this expression from the support sum are given below.
For each column one takes the partitions of eight into \(t\)
positive parts at most six.
\[
\begin{array}{c|rrrrrr}
 t&2&3&4&5&6&7\\ \hline
 \text{minimum lower bound}&11&11&12&12&12&11
\end{array}
\]

If \(t=8\), the eight triples form a linear system with no triangle
of triples with three distinct intersection points. On at most ten
vertices some vertex has degree \(d\ge3\), and \(d\le4\). Its incident
edges use \(2d\) neighbours. Every other edge contains at most one
of these neighbours, by linearity and the triangle prohibition.
At most three vertices lie outside this neighbourhood and its
centre. Their pairs allow at most three further edges, a contradiction.
This proves ordinary freeness. Each copy requires a deletion, proving
the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deletion}]
In each seven-set counted by \(M(n)\), keep four points outside
the uncovered triangle and one inside it. Every pair of the five
is covered. Three resulting five-sets on at most twelve vertices
would have to form a triangle, contrary to~\eqref{eq:turn}.
Thus \(M(n)\le f^{(5)}(n;12,3)\).

Conversely, start with \(f^{(7)}(n;18,3)\) seven-sets witnessing
this maximum. If two meet in at least two vertices, their union
has size at most twelve and is disjoint from all other sets.
Discard all such pairs at a cost of \(O(n)\) sets. The rest meet
pairwise in at most one point and contain no triangle. Put any
copy of \(F^-\) on each. Proposition~\ref{prop:deletion} now
gives the two bounds, and~\cite[Theorem 1.7]{EFR} gives the
asymptotics.
\end{proof}

\clearpage
\appendix
\section{A matching proof of the finite bound}\label{sec:claims}

We give a second proof of Theorem~\ref{thm:finite}. The approach
extends the cluster program of Bodn\'ar et al.~\cite{BPSWZ}.
Its one-weight optimum \(13272/5053\) falls short of the required
\(8/3\) pairs per edge. Closing recursively under more rules can
make the catalogue infinite, as happens for \(1\mid3\)
\cite[Section 5]{BPSWZ}. Instead, we allow six exceptions to the
pair inequality and take a maximal matching along them. The unions
receive their own weights and never participate in a further merge.
The matching in~\cite{Wmatch} uses the sizes of the two parts and
selected claims. Our tests use the two complete claim sets and
yield \(294\) additional isomorphism types.

\subsection{Claims}
Fix a reduced system \(G\). We call \(j\) edges on at most
\(j+1\) vertices a \(j^-\)-configuration, and eight on at most
ten vertices an \(8\)-configuration. For a subgraph \(F\) specified by its edges take \(V(F)=V(E(F))\)
and write \(v(F)=|V(F)|\).
Following~\cite{GKLPS,BPSWZ}, for
\(F\subseteq G\) and \(p=xy\in\pairs{V(G)}\) define the truncated
claim set by
\[
  \cl{F}(p)=\{0\}\cup
  \bigl\{j\in[7]\mid
    \exists D\subseteq E(F),\ |D|=j,\ |p\cup V(D)|\le j+2\bigr\}.
\]
Write \(S_F(p)=\cl{F}(p)\setminus\{0\}\). Allowing \(0\) lets us
ignore any one cluster when adding claims.

\begin{lemma}\label{lem:tight}
If \(D\) witnesses \(j\in S_F(p)\), then
\(p\subseteq V(D)\subseteq V(F)\), \(|V(D)|=j+2\), and
\(D=E(F[V(D)])\). In particular, \(\cl{F}(p)=\{0\}\) for
\(p\notin\pairs{V(F)}\).
\end{lemma}
\begin{proof}
For \(j=1\) the edge has three vertices, and for \(2\le j\le7\)
the absence of a \(j^-\)-configuration gives \(|V(D)|\ge j+2\).
Since \(|p\cup V(D)|\le j+2\), equality holds and \(p\subseteq V(D)\).
An additional edge on \(V(D)\) would give \(j+1\) edges on \(j+2\)
vertices. For \(j\le6\) this is a \((j+1)^-\)-configuration, and for
\(j=7\) it contains an \(8\)-configuration.
\end{proof}

For example, the edges \(abc,abd\) form a diamond. The pair \(cd\) has claim set \(\{0,2\}\) and the other five
pairs have claim set \(\{0,1,2\}\).

For finite sets of integers, \(A_1+\cdots+A_m\) denotes the Minkowski
sum, consisting of all \(a_1+\cdots+a_m\) with \(a_i\in A_i\).
The empty sum of sets is \(\{0\}\).

\begin{lemma}[Addition of claims]\label{lem:add}
For pairwise edge-disjoint \(F_1,\ldots,F_m\subseteq G\) and every
\(p\in\pairs{V(G)}\),
\[
  8\notin\cl{F_1}(p)+\cdots+\cl{F_m}(p).
\]
\end{lemma}
\begin{proof}
Choose one claim \(j_i\) from each summand, with witness \(D_i\),
taking \(D_i=\varnothing\) when \(j_i=0\).
The \(D_i\) have disjoint edge sets and each contributes at most
\(j_i\) vertices outside \(p\). If \(\sum_i j_i=8\), their union has
eight edges on at most \(2+\sum_i j_i=10\) vertices.
\end{proof}
\subsection{Phase 1. Closure under small claims}\label{sec:partitions}

Our partitions are partitions of \(E(G)\) into nonempty parts, called
\emph{clusters}. A rule \(a\mid b\) permits the union of two distinct
parts if one claims \(a\) and the other claims \(b\) at the same pair,
in either order. The first phase uses the rules of~\cite{BPSWZ},
\[
  \R_8=\{1\mid1,\ 1\mid2,\ 2\mid2\}.
\]
Call \(p\) \emph{eligible} in \(F\) if \(S_F(p)\cap\{1,2\}\ne\varnothing\).
Start with the singletons \(\{e\}\) for \(e\in E(G)\). Whenever a pair
is eligible in two distinct parts, replace those parts by their union.
Each step reduces the number of parts. Write \(\PP_1\) for the
terminal partition.

\begin{proposition}\label{prop:unique}
The first partition is independent of the order of the merges.
\end{proposition}
\begin{proof}
Let \(Q\) be any partition in which no pair is eligible in two parts.
Every part constructed in Phase~1 lies in a part of \(Q\), by induction.
This holds for a singleton. At a merge, the two containing parts of
\(Q\) inherit the respective witnesses at the common pair, so they
coincide. Thus any two terminal partitions refine each other.
\end{proof}

\subsection{A catalogue closed under two gluings}

Two parts merged in \(G\) may share vertices besides the selected pair.
To capture every such overlap, we use the following closure from
\cite[Appendix~A]{BPSWZ}. Let
\(\C_1=\mathfrak{F}'_{\R_8}(3,8)\) be the least family of isomorphism
types containing a single edge and closed under the following operations.
All graphs in the family are simple, \(\G\)-free and taken on their
edge supports.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{External gluing.} Take disjoint copies of \(F,H\) in the
family, possibly of the same type. Choose eligible pairs \(p\) in \(F\)
and \(q\) in \(H\), identify them by either bijection, and make no other
identifications. Retain the union precisely when
\begin{equation}\label{eq:external}
  8\notin \cl{F}(p)+\cl{H}(q).
\end{equation}
\item \emph{Internal gluing.} For \(J\) in the family and \(u\ne v\)
with \(\cl{J}(uv)=\{0\}\), identify \(u\) and \(v\). Retain the quotient
\(J/(u=v)\) if it is a simple \(\G\)-free \(3\)-graph with \(e(J)\)
edges.
\end{enumerate}

To justify~\eqref{eq:external}, the two copies have exactly two vertices
in common, so no edges coincide. A set of \(a+b\le8\) edges meeting
both copies takes \(a,b\ge1\) edges from the respective sides.
Their supports have sizes at least \(a+2\) and \(b+2\), and their union
has size at least \(a+b+2\). Equality holds precisely when both sides
are tight and each contains the two identified vertices in its support.
This rules out every crossing \(\ell^-\)-configuration. For \(a+b=8\)
equality is equivalent to complementary claims at the glued pair.
Conversely, such claims give eight edges on ten vertices. The same
argument describes every crossing tight set of at most seven edges.

\begin{proposition}[Coverage of the first partition]\label{prop:coverage}
Every part constructed in Phase~1 is isomorphic to a member of \(\C_1\).
\end{proposition}
\begin{proof}
Induct on the merges, starting with a single edge. Let \(F,H\) be
edge-disjoint parts merged at \(xy\). Glue disjoint copies along \(xy\)
alone to form \(J_0=F\sqcup_{xy}H\). Lemma~\ref{lem:add} gives
\eqref{eq:external}. The natural homomorphism
\(\phi_0\colon J_0\to F\cup H\) is surjective on vertices and bijective
on edges.

Suppose \(\phi_r\colon J_r\to F\cup H\) has these properties and
\(\phi_r(u)=\phi_r(v)\) for distinct \(u,v\). A positive \(j\)-claim
at \(uv\) would map to \(j\) distinct edges on at most \(j+1\)
vertices. This contradicts uniformity for \(j=1\) and freeness for
\(2\le j\le7\). Hence \(\cl{J_r}(uv)=\{0\}\).
Identifying \(u,v\) can neither shrink an edge nor coalesce two edges,
since their final images are distinct triples. The induced map
\(\phi_{r+1}\colon J_r/(u=v)\to F\cup H\) is again vertex-surjective
and edge-bijective. Any forbidden configuration in the quotient would
map to one in \(F\cup H\), as a homomorphism cannot increase its
support. This is therefore a legal internal gluing. Each step removes
one vertex, and the final map is an isomorphism.
\end{proof}

For an internal gluing with \(S_J(uv)=\varnothing\), an edge
shrinking or two edges coinciding would give a claim of size one
or two. A new \(j^-\)-configuration would lift to a tight set
containing \(u,v\). The only remaining obstruction is therefore
eight edges spanning eleven vertices including both \(u,v\).

\subsection{Enumerating the first catalogue}\label{sec:firstenum}

A root is a representative with a distinguished unordered pair.
Count pairs individually, even in the same automorphism orbit.
Reject repeated or undersized edges. Start with all \(S_J(p)\)
empty. For each \(D\subseteq E(J)\) with \(1\le j=|D|\le8\), set \(T=V(D)\)
and perform the following tests.
\begin{equation}\label{eq:scan}
\begin{array}{ll}
 j\le7,\ |T|<j+2 & \text{reject }J,\\
 j=8,\ |T|\le10 & \text{reject }J,\\
 j\le7,\ |T|=j+2 & \text{insert }j\text{ in }S_J(p)
                         \text{ for every }p\in\binom T2.
\end{array}
\end{equation}
Lemma~\ref{lem:tight} proves that these tests recover all claims.
Keep a list \(L\) of representatives in order of insertion.
To \emph{insert} a graph means to apply~\eqref{eq:scan} and append it
only if it passes and its isomorphism type is new.
\begin{enumerate}[label=\arabic*.]
\item Initialize \(L\) with one triple and set \(i=1\).
\item While \(i\le |L|\), put \(F=L_i\). For each \(h\le i\) with
\(h\ge1\), take all eligible roots of \(F\) and of \(L_h\) satisfying
\eqref{eq:external}. Insert the external gluing for both bijections
of the roots.
\item In the same iteration, for every \(uv\) with \(S_F(uv)=\varnothing\),
insert \(F/(u=v)\). Increase \(i\) by one and return to the test in
step~2.
\end{enumerate}
When \(h=i\) use two disjoint copies. Each pair of entries is
processed at the later insertion index, and each entry is tested
for internal gluings. Once the loop ends, the list is closed and
every insertion was legal, so it represents \(\C_1\).

For the isomorphism test, give all vertices one colour. Refine
each vertex colour by appending the multiset of colour pairs opposite
it in incident triples. Rank signatures lexicographically. At
stabilization choose a smallest nonsingleton class, breaking ties by
colour. Branch over its vertices, assigning the chosen one a fresh
colour and repeating. At a discrete colouring, list the sorted
triples in colour order and sort the list. Take the least list
over all branches. Isomorphisms transport this search, and equal
lists give an isomorphism.

The enumeration ends with
\begin{equation}\label{eq:countone}
 |\C_1|=5{,}683,\qquad \max_{F\in\C_1}v(F)=21,\qquad
 \max_{F\in\C_1}e(F)=19 .
\end{equation}
These are outputs. The size and maximum order agree
with~\cite[Appendix A]{BPSWZ}. See Table~\ref{tab:surplus} for the
distribution by edge count.
\subsection{Phase 2. A maximal matching by exact claims}\label{sec:matching}

On subsets of \(\{0,\ldots,7\}\), let \(\R_2\) be the symmetric
relation consisting of the following six pairs and their reverses.
\begin{equation}\label{eq:six}
\begin{array}{ll}
 (\{0,1\},\{0,4,6\}),       &(\{0,1,3\},\{0,4,6\}),\\
 (\{0,1,3\},\{0,3,4,6\}),   &(\{0,1,2,4\},\{0,3,5\}),\\
 (\{0,1\},\{0,3,5\}),       &(\{0,1,2\},\{0,3,5\}).
\end{array}
\end{equation}
These tests require equality of the \emph{entire} truncated claim
sets. For example, adjoining \(3\) to the second set of the first
entry in~\eqref{eq:six} destroys that match.

On \(\PP_1\) join distinct \(F_1,F_2\) if some pair \(p\) satisfies
\((\cl{F_1}(p),\cl{F_2}(p))\in\R_2\).
Take any maximal matching. Replace each matched pair of parts
by its union, obtaining the edge partition
\(\PP_2=\U\sqcup\M\).
Unmatched parts form \(\U\) (type~\(1\)) and matched unions form
\(\M\) (type~\(2\)). No two members of \(\U\) satisfy~\eqref{eq:six}
at any pair, by maximality. Each union consists of just two original
parts. It never enters a further match.

\section{Local inequalities for the two partitions}\label{sec:structure}
\subsection{Small claims survive the change of partition}

Claims of larger sizes can arise from edges in both halves of a
matched cluster. For sizes \(1\) and \(2\), the first partition already
precludes any such witness.

\begin{lemma}[Preservation of \(\R_8\)]\label{lem:preserve}
For \(M=F_1\cup F_2\in\M\) and every pair \(p\),
\[
  S_M(p)\cap\{1,2\}
  =\bigl(S_{F_1}(p)\cup S_{F_2}(p)\bigr)\cap\{1,2\}.
\]
Consequently no two distinct parts of \(\PP_2\) satisfy any of
\(1\mid1,\ 1\mid2,\ 2\mid2\) at a common pair.
\end{lemma}
\begin{proof}
Every witness in one of the two parts remains a witness in \(M\).
Conversely, a witness of size one lies in a single part. If a witness
of size two uses \(e_1\in E(F_1)\) and \(e_2\in E(F_2)\), then
\(|e_1\cup e_2|\le4\), so \(|e_1\cap e_2|\ge2\). Any pair in this
intersection is \(1\)-claimed by both \(F_1\) and \(F_2\), contrary to
termination of Phase~1. This pair need not be \(p\).

Thus if \(p\) were eligible in distinct \(X,Y\in\PP_2\), it would be
eligible in some part of \(\PP_1\) inside \(X\) and some part inside
\(Y\). These two nonempty parts are distinct by edge-disjointness,
again contradicting termination of Phase~1.
\end{proof}

\subsection{Which unions can occur?}

Call the seven sets occurring on either side of~\eqref{eq:six}
\emph{active}. Let \(\C_2\) consist of the isomorphism types obtained
by externally gluing two members of \(\C_1\) at roots whose full
claim sets satisfy~\eqref{eq:six}, using either endpoint bijection.
Here the exact tests replace the eligibility test of Phase~1.
Every entry of~\eqref{eq:six} satisfies~\eqref{eq:external}, so all
these gluings are \(\G\)-free.

\begin{lemma}[No third shared vertex]\label{lem:third}
Every member of \(\C_1\) with an active root is tight.
If \(F_1,F_2\) are matched at \(p=xy\), then
\[
  V(F_1)\cap V(F_2)=\{x,y\},\qquad
  e(F_1)+e(F_2)\in\{6,7,9\}.
\]
In particular every member of \(\M\) is isomorphic to a member of
\(\C_2\).
\end{lemma}
\begin{proof}
For each row \(F\) of the first catalogue, count the pairs \(p\)
with each of the seven exact claim sets by~\eqref{eq:scan}.
For a given set, count the row once if this number is positive, and
add the number itself to the root count. The results are in
Table~\ref{tab:active}. Each row of the table gives the unique
\((N,m)=(v(F),e(F))\) observed for that claim set. In every case
\(N=m+2\).

\begin{table}[htbp]
\centering
\caption{Active roots in the first catalogue. A cluster may contribute
to more than one row.}\label{tab:active}
\begin{tabular*}{.84\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
\(\cl{F}(p)\) & \(N\) & \(m\) & Clusters & Roots \\
\midrule
\(\{0,1\}\)     &3&1& 1& 3\\
\(\{0,1,2\}\)   &4&2& 1& 5\\
\(\{0,1,3\}\)   &5&3& 1& 2\\
\(\{0,1,2,4\}\) &6&4& 2&12\\
\(\{0,3,5\}\)   &7&5& 9&17\\
\(\{0,4,6\}\)   &8&6&42&77\\
\(\{0,3,4,6\}\) &8&6&24&41\\
\bottomrule
\end{tabular*}
\end{table}

Exactly \(18\) of the six-edge clusters occur in both of the last
two rows. The remaining rows have distinct edge counts, so there
are \(1+1+1+2+9+42+24-18=62\) distinct participating clusters.
The root counts add without overlap to \(157\).

By Proposition~\ref{prop:coverage} the table applies to \(F_1,F_2\).
The possible sums of their edge counts are
\[
  1+5=6,\qquad 2+5=1+6=7,\qquad 3+6=4+5=9 .
\]
Write \(m=e(F_1)+e(F_2)\). Both supports contain \(p\) by
Lemma~\ref{lem:tight}. If they shared a third vertex, their union
would have \(m\) distinct edges on at most
\[
            (e(F_1)+2)+(e(F_2)+2)-3=m+1
\]
vertices. For \(m=6,7\) this is an \(m^-\)-configuration. For \(m=9\),
deleting any edge leaves eight on at most ten vertices. Both
possibilities contradict freeness. Thus the union is precisely the
external gluing along \(p\).
\end{proof}

Conversely, every gluing in \(\C_2\) can occur as a matched cluster.
We include the argument for completeness. Theorem~\ref{thm:finite}
needs only the coverage proved in Lemma~\ref{lem:third}.

First, every member of \(\C_1\) can be built by Phase~1 merges on its
own edges. Induct on its construction. For an external gluing, build
the two sides separately and merge them at the chosen eligible pair.
For an internal gluing \(J\to J/(u=v)\), project the earlier merges
to the quotient. The quotient map is bijective on edges, hence injective
on the edge set of every earlier part. No earlier merge pair can be
\(uv\), since its positive claims would persist in \(J\), contrary to
\(S_J(uv)=\varnothing\). Each witness therefore retains its claimed
pair and its distinct edges, and its support cannot grow. Every
projected part is \(\G\)-free as a subgraph of the accepted quotient.

Now build the two sides of a gluing in \(\C_2\) separately. Their
supports intersect precisely in the glued pair \(p\), so there is no
other candidate for a common eligible pair. By~\eqref{eq:six}, \(p\)
is eligible on just one side. The two parts therefore form a terminal
first partition of their union and can be matched in Phase~2.

The number of choices of roots, counting the two sides in the order
displayed in~\eqref{eq:six} and before choosing the endpoint bijection,
is
\[
  3\cdot77+2\cdot77+2\cdot41+12\cdot17+3\cdot17+5\cdot17=807 .
\]
This gives \(1{,}614\) oriented gluings. With the labels of the first
catalogue, keep the labels of the first graph and append the unglued
vertices of the second in increasing order. There are \(1{,}120\)
distinct labelled edge sets, all passing~\eqref{eq:scan}.
The isomorphism test of Section~\ref{sec:firstenum} gives
\[
\begin{array}{c|rrr|r}
  (m,N)&(6,8)&(7,9)&(9,11)&\text{Total}\\ \hline
  \text{Types in }\C_2&10&75&209&294 .
\end{array}
\]
As a separate check, the \(294\) representatives have
\(10\binom82+75\binom92+209\binom{11}2=14{,}475\) vertex pairs.
Of the corresponding identifications, \(7{,}730\) preserve simplicity,
uniformity and the edge count. None is reduced, as also follows
from the bound of \(m+1\) vertices above.

\newpage
\subsection{The weighting inequality}\label{sec:weight}
For a set \(S\subseteq[7]\) put \(S^0=S\cup\{0\}\).
Consider two finite multisets \(\A,\B\) of subsets of \([7]\),
with entries of types \(1,2\), respectively. Write
\(\mathcal L=\A\uplus\B\), retaining all occurrences and their types.
Call \((\A,\B)\) \emph{admissible} if
\begin{enumerate}[label=\textup{(\alph*)}]
\item at most one occurrence in \(\mathcal L\) meets \(\{1,2\}\),
\item for distinct occurrences \(S,T\) in \(\A\) one has
\((S^0,T^0)\notin\R_2\), and
\item \(8\notin\sum_{S\in\mathcal L} S^0\), with Minkowski addition.
\end{enumerate}
In (b) it is essential to test just the unmatched parts. The matching
places no such restriction on a pair involving a matched union.

Let
\[
  \Infam=\{S\subseteq\{3,5,6,7\}\mid \{3,5\}\nsubseteq S\}.
\]
These \(2^4-2^2=12\) sets are exactly those that admit arbitrarily
many repetitions under (a) and (c). Indeed, for a member of \(\Infam\)
any three positive summands total at least nine, and the only
possible decomposition of eight into two elements of \(\{3,5,6,7\}\)
is \(3+5\). Outside \(\Infam\), a set meets \(\{1,2\}\), contains
\(4\), or contains both \(3\) and \(5\). Two occurrences in the
second case give \(4+4\), and in the third case give \(3+5\).

\begin{lemma}[Two-phase weighting]\label{lem:weight}
Let \(W_1,W_2\colon 2^{[7]}\to[0,1]\) satisfy the following conditions.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \(W_1(S)=W_2(S)=0\) for all \(S\in\Infam\).
\item \(0\le W_2(S)\le W_1(S)\le1\) for all \(S\subseteq[7]\).
\item For each \(F\in\C_1\),
\(\displaystyle \wt{F} W_1(S_F(p))\ge \frac83 e(F)\).
\item For each \(M\in\C_2\),
\(\displaystyle \wt{M} W_2(S_M(p))\ge \frac83 e(M)\).
\item For every admissible \((\A,\B)\) in which each occurrence has
positive weight for its type,
\[
        \sum_{S\in\A} W_1(S)+\sum_{T\in\B} W_2(T)\le1 .
\]
\end{enumerate}
Then every \(n\)-vertex \(\G\)-free \(G\) satisfies
\(\displaystyle |E(G)|\le\frac38\binom n2\), which is strictly less
than \(3n^2/16\) for \(n\ge1\).
\end{lemma}
\begin{proof}
First, (1) bounds the number of positive occurrences in any
admissible multiset by three. In fact, at most one can meet
\(\{1,2\}\), at most one can contain \(4\), and at most one can contain
\(\{3,5\}\), even when the occurrences have different types.
Removing zero-weight occurrences preserves admissibility. In (c)
a choice of summands from the remaining entries extends by \(0\) at
each deleted entry. Thus (5) applies to arbitrary finite admissible
multisets without any bound on the number of zero weights.

Choose the partition \(\PP_2\) from Appendix~\ref{sec:claims}.
At \(p\in\pairs{V(G)}\) take one occurrence of \(S_X(p)\) for each
\(X\in\PP_2\), in \(\A\) for \(X\in\U\) and in \(\B\) for \(X\in\M\).
Lemma~\ref{lem:preserve}, maximality of the matching and
Lemma~\ref{lem:add} give (a), (b) and (c), respectively.
Writing \(\tau(X)\) for the type of \(X\), we obtain
\(\sum_{X\in\PP_2} W_{\tau(X)}(S_X(p))\le1\).

By Proposition~\ref{prop:coverage} and Lemma~\ref{lem:third}, each
cluster satisfies its corresponding inequality (3) or (4).
Relabelling preserves every claim, and pairs outside the cluster
support have weight zero by Lemma~\ref{lem:tight} and (1).
Summing in the two orders now gives
\[
 \frac83 |E(G)|
 =\sum_{X\in\PP_2}\frac83 e(X)
 \le\sum_{p\in\binom{V(G)}2}\ \sum_{X\in\PP_2}
               W_{\tau(X)}(S_X(p))
 \le\binom n2 .
\]
Finally \(\frac38\binom n2=3n(n-1)/16<3n^2/16\) for \(n\ge1\).
\end{proof}
\section{The rational certificate}\label{sec:certificate}

Put \(D=144\) and \(w_i(S)=D W_i(S)\) for \(i=1,2\).
The integer target per edge is \((8/3)D=384\).
Table~\ref{tab:weights} specifies the certificate. In this section
a string of distinct increasing digits in place of a set denotes the
set of those digits, so \(146\) stands for \(\{1,4,6\}\). The
automatically available claim \(0\) is omitted.

\begin{table}[htbp]
\centering
\caption{Numerators \(w_1=144W_1\) and \(w_2=144W_2\).
Both vanish on all \(64\) unlisted sets.}\label{tab:weights}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{\hspace{1.8em}}lrr@{\hspace{1.8em}}lrr@{\hspace{1.8em}}lrr@{}}
\toprule
\(S\)&\(w_1\)&\(w_2\)&\(S\)&\(w_1\)&\(w_2\)&\(S\)&\(w_1\)&\(w_2\)&\(S\)&\(w_1\)&\(w_2\)\\
\cmidrule(r){1-3}\cmidrule(r){4-6}\cmidrule(r){7-9}\cmidrule{10-12}
1       & 128 &   0 & 1245    & 144 &   0 & 12356   & 144 & 144 & 12457   & 144 &   0 \\
2       & 123 &   0 & 345     &  15 &   0 & 456     &  16 &  16 & 3457    &  21 &   0 \\
12      & 129 &   0 & 1345    & 130 &   0 & 12456   & 144 & 144 & 23457   &  36 &   0 \\
13      & 144 &   0 & 2345    & 102 &   0 & 3456    &  16 &  16 & 123457  & 144 &   1 \\
\addlinespace[3pt]
23      &  72 &   0 & 12345   & 144 &   0 & 13456   & 144 & 144 & 467     &  35 &  35 \\
123     & 144 &   0 & 46      &  24 &   0 & 23456   & 144 &  58 & 12467   & 126 & 126 \\
24      &  96 &   0 & 146     & 126 & 126 & 123456  & 144 & 144 & 3467    &  13 &  13 \\
124     & 144 &   0 & 246     & 126 &   0 & 1237    & 139 & 139 & 123467  & 144 & 144 \\
\addlinespace[3pt]
134     & 144 &   0 & 1246    & 126 &   0 & 47      &   3 &   3 & 3567    & 109 & 109 \\
234     &  96 &   0 & 346     &  16 &   0 & 1247    &  74 &  74 & 123567  & 144 & 144 \\
1234    & 144 &   0 & 1346    &  76 &   0 & 12347   &  75 &  75 & 4567    & 144 & 144 \\
35      &  18 &   0 & 2346    &  40 &   0 & 157     &  23 &  23 & 124567  & 144 & 144 \\
\addlinespace[3pt]
135     & 120 &   0 & 12346   & 144 &   0 & 357     &  18 &   0 & 34567   & 144 & 144 \\
235     &  15 &   0 & 356     &  16 &  10 & 1357    &  84 &   0 & 134567  & 120 & 120 \\
1235    & 144 &   0 & 1356    &  80 &   0 & 12357   & 144 &   0 & 234567  &  26 &   0 \\
45      &  15 &   0 & 2356    &  24 &   0 & 457     &  21 &   0 & 1234567 & 144 & 144 \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{The cluster inequalities}

Inspection of the \(128\) subsets gives
\(0\le w_2(S)\le w_1(S)\le144\), with \(64\) positive values of
\(w_1\) and \(26\) of \(w_2\). The remaining \(64\) subsets outside
the table include all \(12\) members of \(\Infam\). This proves
conditions (1) and (2) of Lemma~\ref{lem:weight}.

For (3) and (4), compute the integer surplus
\begin{equation}\label{eq:surplus}
 \Delta_i(F)=\wt{F} w_i(S_F(p))-384e(F)
       \qquad(F\in\C_i).
\end{equation}
For example, a single edge has \(3\cdot128=384\) units of weight
in the first catalogue. For two edges sharing two vertices the
calculation is \(5\cdot129+123=768\), using the six pairs described
after Lemma~\ref{lem:tight}. Both give equality.

For each \(F\), start a counter at \(-384e(F)\). Apply
\eqref{eq:scan} and add the table entry for each pair once, regardless
of how many witnesses produced its claims. Group the final counters
by edge count, recording their minimum and the number that vanish.
Table~\ref{tab:surplus} gives the results. We distinguish equality in
the weight inequality from tightness of the support.

\begin{table}[htbp]
\centering
\caption{Cluster counts, minimum surpluses and equality counts by
number of edges. A dash indicates an empty family.}
\label{tab:surplus}
\small
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}r rrr rrr@{}}
\toprule
& \multicolumn{3}{c}{First catalogue \(\C_1\)}
& \multicolumn{3}{c}{Second catalogue \(\C_2\)}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
\(e(F)\)& Types & \(\min\Delta_1\) & Equality
        & Types & \(\min\Delta_2\) & Equality\\
\midrule
 1 &    1 &    0 &  1 & -- & -- & --\\
 2 &    1 &    0 &  1 & -- & -- & --\\
 3 &    3 &    0 &  2 & -- & -- & --\\
 4 &   10 &    0 &  4 & -- & -- & --\\
 5 &   40 &    0 &  6 & -- & -- & --\\
 6 &  201 &    0 & 12 & 10 &  0 &  4\\
 7 & \(1{,}159\) & 0 & 4 & 75 & 0 & 2\\
 9 &  199 &   36 &  0 &209 &  0 &  2\\
11 &  267 &   84 &  0 & -- & -- & --\\
13 &  360 &  120 &  0 & -- & -- & --\\
15 &  445 & \(1{,}140\) & 0 & -- & -- & --\\
17 &  963 & \(2{,}160\) & 0 & -- & -- & --\\
19 & \(2{,}034\) & \(3{,}180\) & 0 & -- & -- & --\\
\midrule
All & \(5{,}683\) & 0 & 30 & 294 & 0 & 8\\
\bottomrule
\end{tabular*}
\end{table}

In particular, for \(i=1,2\) and every \(F\in\C_i\),
\[
   144\wt{F} W_i\bigl(\cl{F}(p)\setminus\{0\}\bigr)\ge384e(F).
\]
There are \(30\) equality cases for \(i=1\) and \(8\) for \(i=2\).
\subsection{The pair inequality}\label{sec:pair}

We first check (5) directly from the printed weights. Call a set
\emph{eligible} if it meets \(\{1,2\}\), as for roots in Phase~1.
At most one occurrence is eligible. Of two positive occurrences
neither of which is eligible, one must contain \(4\) and the other
must contain both \(3\) and \(5\). The former cannot contain \(3\)
or \(5\), and the latter cannot contain \(4\), by (c).
Their respective numerators are therefore at most \(35\) and \(109\),
with sum at most \(144\).

For an eligible \(S\) and an ineligible \(T\) of positive weight, (c) says
exactly that \(S\cap\{8-j\mid j\in T\}=\varnothing\) when just these
two entries are present. Delete the forbidden digits from consideration
in the \(S\)-column of Table~\ref{tab:weights}. The following are all
the cases with \(w_1(S)+w_1(T)>144\).
\[
\begin{array}{c|rrrrrr}
 S & 1 & 13 & 13 & 124 & 1 & 12\\
 T & 46 & 46 & 346 & 35 & 35 & 35\\ \hline
 w_1(S)+w_1(T) & 152 & 168 & 160 & 162 & 146 & 147
\end{array}
\]
For clarity, the only possible \(T\)'s with a compatible eligible set
of positive weight are listed below. The second row gives the
largest remaining \(w_1(S)\) after excluding the six cases above.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rrrrrrrrrrrr}
 T & 35&45&345&46&346&356&456&3456&47&357&457&3457\\ \hline
 \max w_1(S)&126&129&129&120&128&128&128&128&123&126&123&123
\end{array}
\]
Indeed, every other positive ineligible set contains both \(6\)
and \(7\). Each of the six exceptions is excluded for two type~\(1\)
entries by~\eqref{eq:six}, and every set in an exception has \(w_2=0\).
This proves the two-entry bound for both types, since \(w_2\le w_1\).

With three positive entries there must be an eligible set, a set
containing \(4\) and a set containing both \(3\) and \(5\), all
distinct occurrences. The eligible set cannot contain \(1\), since
\(1+4+3=8\). It must contain \(2\), so neither other set contains
\(6\). The eligible set itself avoids \(3,4,5\) by (c).
Table~\ref{tab:weights} now leaves only \(2\) for the eligible set,
\(47\) for the set containing \(4\), and \(35\) or \(357\) for the
last set. Only \(47\) can take either
type. Each of the four resulting choices has numerator
\(123+3+18=144\).

\paragraph{Exhaustive count.}
For an independent check, order the \(90\) positive entries \((i,S)\)
first by type and then by \(\sum_{j\in S}2^{j-1}\).
Start with the empty list and \(P=\{0\}\). At each node record the
sum of the numerators, then try every entry at least as large as the
last, allowing repetition. Require (a) and (b), and form
\[
 P'=\{a+b\mid a\in P,\ b\in S^0,\ a+b\le8\}.
\]
Reject the extension if \(8\in P'\), and otherwise recurse with \(P'\).
Inductively \(P\) consists of exactly the attainable sums up to eight,
since subsequent summands are nonnegative. Admissibility is inherited
by sublists. Thus every admissible multiset appears once in sorted
order. The search records every node, with no reduction to maximal
multisets. Its counts are
\[
\begin{array}{c|rrrr|r}
 \text{Length} &0&1&2&3&\text{Total}\\ \hline
 \text{Multisets}&1&90&81&4&176 .
\end{array}
\]
The largest weight is \(144/144=1\), as required in (5).

\begin{proof}[Second proof of Theorem~\ref{thm:finite}]
All five conditions of Lemma~\ref{lem:weight} hold for the two
functions in Table~\ref{tab:weights}. The lemma gives the asserted
finite bound and its strict quadratic consequence.
\end{proof}

\section{Verification and the one-weight obstruction}\label{sec:verification}

\subsection{Finite calculations}

The companion verifier checks closure without pruning roots by
automorphisms. Starting from the edge lists, it tests freeness,
recomputes the claim histograms and checks pairwise nonisomorphism.
Among the \(208{,}579\) eligible roots, \(57{,}701\)
unordered pairs with repetition satisfy~\eqref{eq:external}. Trying
both bijections gives \(115{,}402\) oriented external gluings of \(5{,}561\)
types. Of the \(142{,}239\) roots with empty positive claim set,
\(2{,}058\) give valid internal identifications of \(505\) types.
Every output belongs to the catalogue, and \(384\) types occur both
ways. Including the single edge leaves no row unreached, since
\(1+5{,}561+505-384=5{,}683\). External gluing increases the edge
count of either parent. Internal gluing preserves it and removes one
vertex. Lexicographic induction on \((e(F),-v(F))\) in this finite
list therefore recovers every row from the single edge.

A second scan checks the first weight inequalities. The verifier
also reconstructs all matched unions from the active roots, checks
the second inequalities before passing to isomorphism types, and
counts the admissible multisets in Section~\ref{sec:pair}.
All these checks use integer arithmetic.

The \(277\) constraints recorded for the weight search concern
both types of all \(116\) sets outside \(\Infam\). Discard a multiset
if some type~\(2\) entry can be changed to type~\(1\) admissibly,
using \(W_2\le W_1\). There are \(39,222,16\) inclusion-maximal
survivors of lengths one, two and three. The verifier uses neither
reduction for its \(176\) tests on the final positive entries.

\subsection{A dual certificate}
For comparison, consider the program of
Bodn\'ar et al.~\cite[Appendix~A]{BPSWZ} on \(\C_1\).
It requires a single nonnegative weight function \(W\), zero on
\(\Infam\), to give each cluster \(F\) weight at least \(t e(F)\).
Each multiset satisfying (a) and (c) of Section~\ref{sec:weight}
has weight at most one. With the digit notation of
Table~\ref{tab:weights} and catalogue rows numbered from one, use
the following four cluster inequalities.
\[
\begin{array}{rrrl}
\text{Row}&e(F)&\text{Multiplier}&\text{Weight of }F\\ \hline
12   &4&198&4W(4)+W(24)+10W(124)\\
754  &5&720&4W(35)+W(135)+12W(1235)\\
854  &6&60 &12W(46)+W(246)+15W(1246)\\
1767 &7&43 &6W(357)+18W(12357)
\end{array}
\]
For the eight \(\R_8\)-admissible multisets \(L\) below, use the
pair constraints \(\sum_{S\in L}W(S)\le1\).
\[
\begin{array}{lr@{\qquad}lr}
\text{Multiset}&\text{Multiplier}&\text{Multiset}&\text{Multiplier}\\ \hline
1235       &7{,}848 &(124,35)  &1{,}980\\
12357      &774     &(35,1246) &900\\
(4,1235)   &792     &(135,46)  &720\\
(24,357)   &198     &(246,357) &60
\end{array}
\]
Sum each group with the indicated multipliers. Every \(W(S)\) with
\(S\notin\Infam\) has the same coefficient in both sums, for example
\(4\cdot720=1{,}980+900\) for \(W(35)\). Cancelling gives
\[
  (198\cdot4+720\cdot5+60\cdot6+43\cdot7)t
       =5{,}053t\le13{,}272.
\]

The weights supplied with~\cite{BPSWZ} attain this bound. Exact
rational substitution recovers the \(22\) equality types in their
ancillary list. The dual bound alone rules out \(t=8/3\) here.

\subsection{Scope of the Lean formalization}

Lean~4 proves Theorem~\ref{thm:finite} for all \(n\), including
its strict consequence for \(n\ge1\). The only hypotheses are
uniformity and reducedness. The proof covers every part generated
in Phase~1 and constructs a terminal partition represented in the
first catalogue. The active-root checks supply tightness and the
allowed sizes for the intersection argument. Lean verifies the
local bounds for all \(5{,}683\) first and \(294\) second entries,
the pair inequality for arbitrary finite indexed families with
repetitions, and the two-phase weighting argument. Thus neither
coverage nor certificate validity is assumed. Distinctness of
codes in Lean suffices together with coverage. Nonisomorphism
is checked separately. Lean also proves the one-weight dual bound.

For ordinary systems Lean proves the reduction and
\(\limsup_{n\to\infty} f^{(3)}(n;10,8)/n^2\le 3/16\).
Its deduction of Theorem~\ref{thm:main} assumes that for each
\(\varepsilon>0\) this ratio is eventually at least
\(3/16-\varepsilon\), as proved by Pikhurko and Sun~\cite{PS}.
The lower bound and the arguments in
Sections~\ref{sec:group}--\ref{sec:delete} for the template,
stability, six-edge and deletion results lie outside the
formalization.

\paragraph{Data and code availability.}
The \href{https://github.com/zxcipo753/brown-erdos-sos-ten-eight-three-sixteenths}{companion repository}
contains the catalogue, weights, verification programs and Lean
sources for the matching proof. The
\href{https://doi.org/10.5281/zenodo.25315799}{archived package}
contains the corresponding source materials.
\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}